\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,longtable,array,calc,graphicx}
\usepackage[margin=25mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample at q=7 to Theorem 2 of Lewis and Schuur},pdfauthor={Siyuan Li}}
\usepackage{xurl}
\begin{document}
\begin{center}\Large\bfseries A counterexample at $q=7$ to Theorem 2 of Lewis and Schuur\par\medskip\large\normalfont Siyuan Li\end{center}
\begin{abstract}
Theorem 2 of Lewis and Schuur asserts a dichotomy for nondegenerate cubics over finite fields of size $q\ge 7$. At $q=7$ we exhibit a smooth plane cubic with exactly three rational points, all on the line $y=0$, although $y$ does not divide its defining form. Thus both alternatives fail at the stated endpoint. For this example, the two geometric points above infinity in the auxiliary count of case~(c) are not rational.
\end{abstract}
Take \(k=\mathbb F_7\) and put

\[
F(x,y,z)=zx^2+2y^3-z^3,\qquad H(x,y,z)=y.
\]

This pair is a counterexample at the endpoint \(q=7\) of D. J. Lewis and S. E. Schuur, \href{https://doi.org/10.1515/crll.1973.262-263.293}{\emph{Varieties of small degree over finite fields}}, \emph{J. reine angew. Math.} \textbf{262/263} (1973), 293--306, \href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689_0262_0263:00000303/full/1300,/0/default.jpg}{Theorem 2, p. 295}.

The stated hypotheses allow any field of size \(q\ge 7\), a nondegenerate cubic with a rational point, and a linear form. The first alternative asks for a nonsingular rational zero of the cubic outside the given hyperplane. The other requires a factorization \(F=HQ\) where \(Q\) has no rational zero outside that hyperplane and has order at most two.

\section{Verification}\label{verification}

The authors use projective points and define order by minimizing the number of variables present after an invertible linear substitution over \(k\) (\href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689_0262_0263:00000301/full/1300,/0/default.jpg}{pp. 293}--\href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689_0262_0263:00000302/full/1300,/0/default.jpg}{294}). A ternary form is nondegenerate precisely when its order is three.

\textbf{Order and smoothness.} The gradient is \[
(2xz,\ 6y^2,\ x^2-3z^2).
\] Its three entries are linearly independent as polynomials, by the coefficients of \(xz,y^2,x^2\). If \(F(Au)\) omitted a variable, differentiating in that variable and substituting \(u=A^{-1}v\) would give a zero linear combination with coefficients from a nonzero column of \(A\). Thus the order is three. Even over an algebraic closure, vanishing of the gradient forces \(y=0\) and \(xz=0\), then \(x=z=0\). Hence the projective cubic is smooth.

\textbf{Both alternatives fail.} At \(z=0\) the only point is \([1:0:0]\). At \(z=1\) we have \(x^2=1-2y^3\). A nonzero cube is \(1\) or \(-1\), giving \(6\) or \(3\) on the right, both nonsquares. Thus the full list is \[
[1:0:0],\qquad [1:0:1],\qquad [-1:0:1].
\] In particular a rational zero exists, yet there is no rational zero off \(H=0\), even without a nonsingularity requirement. The factorization is impossible since \(F(0,0,1)=-1\) and \(H(0,0,1)=0\). This example does not address \href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689_0262_0263:00000307/full/1300,/0/default.jpg}{Theorem 3, p. 299}, which requires order at least four.

The underlying curve and count are familiar. On \(z=1\), putting \(U=-y\) and \(V=2x\) gives \(V^2=U^3+4\). Steven Galbraith records the count of three points for this curve in \href{https://www.math.auckland.ac.nz/~sgal018/crypto-book/ch9.pdf\#page=24}{\emph{Mathematics of Public Key Cryptography}, Example 9.10.23, p. 188}.

\section{The point count in case (c) --- a written check}\label{the-point-count-in-case-c-a-written-check}

In \href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689_0262_0263:00000306/full/1300,/0/default.jpg}{case (c), p. 298}, take \(C(1,t)=2-t^3\) and the nonsquare \(\eta=3\). The auxiliary equation is \(r^2=-\eta t C(1,t)=3(t^4-2t)\). For \(t=0,1,\ldots,6\) the right side takes the values \(0,4,1,1,2,4,2\), giving \(13=2q-1\) affine points as in the paper.

At infinity put \(u=1/t\) and \(w=r/t^2\). Then \(w^2=3(1-2u^3)=u^3+3\). The two geometric points over \(u=0\) satisfy \(w^2=3\), so neither is rational. This cubic model is smooth, with a single point at infinity corresponding to \((t,r)=(0,0)\). Its projective count is therefore \(12+1=13\). The deviation in \href{https://www.math.auckland.ac.nz/~sgal018/crypto-book/ch9.pdf\#page=20}{Hasse\textquotesingle s bound} is \(|13-8|=5\le 2\sqrt 7\). The printed expression \(|2q-1+1-q|=7\) would count two additional rational points at infinity on the quartic, which its nonsquare leading coefficient rules out.

\section{A ternary slice}\label{a-ternary-slice}

Set \(x=Y+2Z\), \(y=X\), \(z=Z\), with inverse \((X,Y,Z)=(y,x-2z,z)\). Expanding \(Z(Y+2Z)^2+2X^3-Z^3\) gives \[
T(X,Y,Z)=2X^3+Y^2Z+4YZ^2+3Z^3.
\] Consequently \(T=0\) over \(k\) implies \(X=0\). In the notation preceding \href{https://arxiv.org/pdf/1001.1055v1\#page=14}{J. Zahid, arXiv:1001.1055v1, Lemma 10, p. 14}, take \(c=2\), \(d=3\), \(u=Z\), \(v=4Z^2\) and \(w=0\). Then \(u(X,1)=1\), and \(w\) has no term of \(X\)-degree above two. To avoid any convention for the degree of zero, replacing \(Y\) by \(Y+X\) keeps the same obstruction and gives \(v=2XZ+4Z^2\) and \(w=X^2Z+4XZ^2\).

Thus the \textbf{displayed ternary conditions alone} do not imply the conclusion of Lemma 10 for \(q>3\). No claim is made about realizing the slice under all earlier ambient hypotheses. This example does not challenge \href{https://arxiv.org/pdf/1001.1055v1\#page=1}{the p-adic Theorem 1}, which assumes residue field size greater than 293. The comparison concerns the cited preprint version only. The journal version has not been checked here.

\section{What Lean checks}\label{what-lean-checks}

\href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/Seven.lean}{Seven.lean} uses only the standard library. It verifies the residue operations on \texttt{Fin\ 7}, checks the zero sets of \(F\) and \(T\) independently on all 343 triples each, checks the change of variables pointwise and rules out even a function \(G\) with \(F=HG\). All exhaustive table checks use \texttt{decide\ +kernel}.

For an additional proof of order, \texttt{Seven.all\_essential} shows that after any bijective additive change fixing zero, every coordinate affects the value. A missing variable would make translation by the corresponding column a period. The kernel checks that a period tested at \(0,e_1,-e_1,e_3\) must be zero. The bridge to order is that every invertible linear map satisfies these hypotheses and syntactic absence implies functional independence. The converse is unnecessary. \texttt{Seven.gradient\_zero} proves the implication from the three gradient equations using explicit multiplicative hypotheses valid over every extension of \(k\).

The projective interpretation, formal differentiation, polynomial expansion and comparison with the articles are the written arguments above. Lean verifies the algebraic certificates without encoding the articles.

\section{Reproduction}\label{reproduction}

With Elan and Python 3.10 or later, run \texttt{python\ -X\ utf8\ -B\ verify.py} from the repository root (the directory containing \texttt{Seven.lean}) after checking out \href{https://github.com/SatoriYoukai/lewis-schuur-f7/tree/b195c581ac4dab1a98214a33772b6b28fa8600b2}{revision \texttt{b195c581ac} of \texttt{SatoriYoukai/lewis-schuur-f7}}. An optional argument selects a parent directory for fresh build files. The \href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/lean-toolchain}{toolchain} pins Lean 4.33.1 at commit \texttt{819816b2e0a3bf405af45ae5c7af2491d8f5bee6}. There are no Mathlib or Lake package dependencies.

\href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/verify.py}{verify.py} builds the module with one worker, audits all 13 printed declarations and invokes \href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/Replay.lean}{Replay.lean} to recheck the module with the toolchain\textquotesingle s own kernel against its imports. The \href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/axioms.txt}{axiom report} contains only \texttt{propext} and \texttt{Quot.sound}, a subset of the allowed list including \texttt{Classical.choice}. The \href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/replay.txt}{replay report} identifies the checked module. Both checks assume a trusted Lean installation.

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. AI agents prepared the argument and the supporting Lean checks. The Lean files check algebraic certificates. The interpretation of the literature and the projective arguments are given in writing. AI also assisted with preparation of this edition. This manuscript is primarily AI-generated. The mathematical arguments have not been independently verified by a human. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/lewis-schuur-f7/tree/b195c581ac4dab1a98214a33772b6b28fa8600b2}{Public project materials, revision \texttt{b195c581ac}.}\par\endgroup
\end{document}